\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage{tikz}
\definecolor{ink}{HTML}{124B64}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Marcus Ritt},pdftitle={Weighted throughput in serial batches}]{hyperref}
\usepackage[capitalise]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\grid}{\mathcal G}
\newcommand{\ex}{\mathcal E}
\newcommand{\HH}{\widehat H}
\title{\bfseries Weighted throughput in serial batches}
\author{Marcus Ritt\thanks{Instituto de Inform\'atica, Universidade Federal do Rio Grande do Sul, Porto Alegre, Brazil.}}
\date{\small 26 December 2026}
\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
We seek a maximum-weight subset of $n$ jobs that can be scheduled in serial batches on one machine. Each job takes $p$ time units, so a batch of $q$ jobs takes $qp$. The batch must start no earlier than the latest release date of its jobs and finish by their earliest deadline. Setup time between batches is constant. Baptiste (2000) gave an $O(n^{14})$ algorithm for unrestricted batch sizes. For agreeable release dates and deadlines, we use totally monotone matrix search to construct an optimal schedule in $O(n^4\log^3(2n))$ time if batch sizes are unrestricted and $O(n^4\log^4(2n))$ time otherwise. If deleting $h$ jobs makes the windows agreeable, these time bounds increase by a factor of at most $2^h(h+1)^2$. The bounds for agreeable windows also hold when each window strictly contains only a bounded number of other windows. For arbitrary windows, we group jobs into blocks in deadline order and reduce the problem to max-plus matrix multiplication. Using Liu's algorithm, we obtain a deterministic running time of $O(n^{13.34705})$.
\end{abstract}

\section{Model and results}\label{sec:intro}

Consider $n>0$ jobs indexed by $[n]=\{1,\ldots,n\}$. Job $i$ has release date $r_i$, deadline $d_i\ge r_i$, nonnegative weight $w_i$ and processing time $p>0$ common to all jobs. Let $B$ be the maximum number of jobs per batch. A batch of $q\in[B]$ jobs occupies the machine during $[u,u+qp)$. All members must be available at the start and are delivered together at completion. Thus each member must satisfy $r_i\le u$ and $u+qp\le d_i$. Following Baptiste~\cite{bap}, we require $s\ge0$ units of setup time between consecutive batches. Setup may precede job releases, and the first batch requires no setup. We seek a feasible schedule of maximum total job weight. The case $B=n$ allows arbitrary batch sizes. Windows $[r_i,d_i]$ are \emph{agreeable} if there is a \emph{common order} of the jobs such that $r_1\le\cdots\le r_n$ and $d_1\le\cdots\le d_n$. The weights have no ordering restriction. Throughout, we write $L=\log_2(2n)$ and $\overline{W}=1+\sum_i w_i$.

If every batch, including the first, requires setup, a batch starting at $u$ has its setup during $[u-s,u)$. If setup may begin only after the batch's jobs are released, replace $r_i$ by $r_i+s$. If the machine becomes available at time $\tau$, impose the additional lower bound $\tau+s$ on processing starts. Both adjustments preserve any common order.

Equivalently, we may minimize the total weight of tardy jobs, since omitted jobs can be appended after all deadlines.

Write
\[
 R=\min\bigl\{\card{\set{r_i:i\in[n]}},\card{\set{d_i:i\in[n]}}\bigr\}
\]
and $\lambda_B=4-[B=n]$.\footnote{For a proposition $P$, $[P]=1$ if $P$ is true and $0$ otherwise.}

We may assume there are $R$ distinct release dates. Otherwise, reverse time, replacing each window $[r_i,d_i]$ by $[-d_i,-r_i]$. This preserves feasibility, weights and strict containment of windows, and reverses any common order.

Unless stated otherwise, we index jobs in lexicographic order of $(d_i,r_i)$. For agreeable windows this is a common order.

\begin{theorem}\label{thm:main}
For agreeable windows, we can find an optimal schedule in $O(R n^3\min\{B,L^{\lambda_B}\})$ time and $O(R n^3)$ space.
\end{theorem}

The simpler of our two algorithms takes $O(BRn^3)$ time, hence $O(n^5)$ in the worst case. It gives the better bound whenever $B<L^{\lambda_B}$.

\begin{theorem}\label{thm:extra}
Let $h$ be the minimum number of deletions leaving agreeable windows. An optimal schedule for the original instance can be constructed in $O(2^h(h+1)Rn^3\min\{B,(h+1)L^{\lambda_B}\})$ time and $O(2^hRn^3)$ space.
\end{theorem}

A different measure of disorder counts strict containments. Put
\[
 K=1+\max_{j\in[n]}\card{\set{i\in[n]:[r_i,d_i]\subseteq(r_j,d_j)}}.
\]
Thus $K=1$ characterizes agreeable windows. Neither parameter bounds the other. If the windows form $n/2$ mutually disjoint pairs, each consisting of two strictly nested windows, then $K=2$ and $h=n/2$. Conversely, one window enclosing an agreeable family can give $K=n$ and $h=1$.

For fixed $K$, \cref{prop:fixed} recovers the time and space bounds of \cref{thm:main} using only elementary operations.

For arbitrary windows, we use max-plus matrix multiplication to process blocks of jobs in deadline order. With Liu's algorithm~\cite{liu}, this improves Baptiste's~\cite{bap} $O(n^{14})$ bound for unrestricted batch sizes to $O(n^{13.34705})$ time for any maximum batch size $B$. For equal weights we need only $O(n^{10})$ time.

\Cref{tab:results} also covers the case where we compute $K$ after setting aside $f$ specified jobs. All jobs remain eligible for selection.

\begin{table}[!ht]
\centering
\small
\caption{Running times for constructing an optimal schedule.}\label{tab:results}
\smallskip
\renewcommand{\arraystretch}{1.17}
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Case & \multicolumn{2}{l}{Running time} & Result\\
\midrule
Agreeable windows & \multicolumn{2}{l}{$O(Rn^3\min\{B,L^{\lambda_B}\})$} & \cref{thm:main}\\
Agreeable after $h$ deletions & \multicolumn{2}{l}{$O(2^h(h+1)Rn^3\min\{B,(h+1)L^{\lambda_B}\})$} & \cref{thm:extra}\\
\addlinespace
Fixed $K$ & \multicolumn{2}{l}{$O(Rn^3\min\{B,L^{\lambda_B}\})$} & \cref{prop:fixed}\\
Variable $K$ & \multicolumn{2}{l}{$O(nM(\nu^{\alpha-1}K^{2\alpha-2}C^{(3\alpha-1)/2}+K^2CL^{\lambda_B}))$} & \cref{thm:trade}\\
$K$ with $f$ exceptions & \multicolumn{2}{l}{$O(3^f nM(\kappa^{10}+\kappa^3L^{\lambda_B}))$} & \cref{thm:hybrid}\\
\midrule
Arbitrary windows & Parameterized time & Worst case & Result\\
\midrule
Deadline prefixes & $O(nB(MB)^\alpha)$ & $O(n^{2+4\alpha})$ & \cref{sec:base}\\
Deadline blocks & $O(nB^{(\alpha-1)/2}(MB)^\alpha)$ & $O(n^{(1+9\alpha)/2})$ & \cref{thm:block}\\
Equal weights & --- & $O(n^{10})$ & \cref{thm:jumps}\\
At most two distinct weights & --- & $O(n^{12})$ & \cref{thm:jumps}\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}
Here $M=Rn^2$, $\nu=\min\{R,K\}$, $C=\min\{B,K\}$ and $\kappa=K+f$. We assume that max-plus products of order $m$ take $O(m^\alpha)$ time, with $8/3\le\alpha\le3$. The lower limit ensures that this bound covers the remaining work per block. For $\alpha=2.8549$ (Liu~\cite[Theorem 1.1]{liu}), the deterministic worst-case bounds are $O(n^{13.4196})$ for prefixes and $O(n^{13.34705})$ for blocks.
\end{minipage}
\end{table}

We assume constant-time arithmetic, comparisons and array access, with words large enough to address the stated space.

\paragraph{Related work.}
Hochbaum and Landy~\cite{hl} studied the problem with a common release date. Baptiste~\cite{bap} gave a dynamic program for a larger family of objectives with unrestricted release dates and equal processing times. His Section~3.3 gives $O(n^{14})$ time for serial batches of unrestricted size. We use the time grid and a specialization of the exchange argument from that work. Hermelin, Mnich and Omlor~\cite{hmo} studied the parameters counting distinct job data and the effect of restricting batch sizes, including settings with unequal processing times. The parameter $h$ allows arbitrarily many distinct releases, deadlines and weights even at $h=0$.

\paragraph{Approach.}
For agreeable windows, we propose a dynamic program over prefixes of the common order and completion times. For each prefix and time $z$, we maximize the weight of jobs in the prefix that can be completed by $z$. We give two ways to evaluate the recurrence. The first considers each batch size separately and is preferable when the maximum batch size $B$ is small. The second processes multiple batch sizes simultaneously by grouping start and completion times on a common arithmetic progression. Both algorithms exploit totally monotone matrices to accelerate the recurrence.

For arbitrary windows a job with an earlier deadline may have to run after a later-deadline job. In \cref{sec:base} we split the schedule at the batch containing the selected job of latest deadline. We first evaluate this recurrence by matrix products. Then we exploit the fact that fewer than $K$ jobs need be considered after the split, allowing us to reuse the grouped algorithm for the remaining prefix.

\begin{table}[!ht]
\centering
\small
\caption{Main notation.}\label{tab:notation}
\smallskip
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$n$ & Number of jobs, ordered by $(d_i,r_i)$ unless stated otherwise\\
$r_i,d_i,w_i$ & Release date, deadline and weight of job $i$\\
$p,s$ & Processing time per job and setup time between batches\\
$B,q$ & Maximum and actual batch size\\
$\overline{W}$ & $1+\sum_i w_i$\\
\addlinespace
$R$ & Number of distinct release dates after time reversal, if needed\\
$M$ & $Rn^2$\\
$h$ & Minimum number of jobs whose removal leaves agreeable windows\\
$K-1$ & Maximum number of other windows strictly contained in one window\\
$L,\lambda_B$ & $\log_2(2n)$ and $4-[B=n]$\\
\addlinespace
$x_a$ & Time $r+bs+ap$ on the progression for release date $r$ and $b$ setups\\
$\grid$ & Sorted union of all progressions\\
$x_y,x_t$ & Start and completion of a batch on one progression, with $q=t-y$\\
\addlinespace
$W(j,z)$ & Maximum total weight schedulable by time $z$ among jobs $1,\ldots,j$\\
$H(k,j,q)$ & Total weight of the $q$ heaviest jobs in $(k,j]$\\
\bottomrule
\end{tabular*}
\end{table}

\section{Dynamic programming for agreeable windows}\label{sec:dp}

\begin{lemma}\label[lemma]{lem:order}
In any feasible schedule, the selected jobs of an agreeable subset can be rearranged in common order without changing batch sizes, processing times or the assignments of other jobs.
\end{lemma}
\begin{proof}
List the selected jobs of the agreeable subset in batch order. Suppose $j$ immediately precedes $i$ although $i<j$. If both belong to the same batch, swap them in the list. Otherwise exchange their batches. Job $i$ is available at the earlier start since $r_i\le r_j$, and now completes earlier. Job $j$ starts later and meets its deadline since $d_i\le d_j$. Each swap removes one inversion.
\end{proof}

For the rest of \cref{sec:dp,sec:transfer,sec:group}, assume the windows are agreeable.

Following Baptiste~\cite[Section 2.1]{bap}, for each release value $r$ and integer $0\le b<n$, form the progression
\[
 x_a=r+bs+ap,\qquad 0\le a\le n .
\]
Let $\grid$ be the sorted array of distinct time points occurring in these progressions. It has at most $Rn(n+1)$ entries. For each progression, we store the position of every $x_a$ in $\grid$.

Any feasible sequence of batches can be scheduled on $\grid$ as follows. Start each batch as soon as all its jobs have been released and any required setup is complete. This moves no batch later. A release that determines a start begins a new progression with $b=0$. Continuing from a preceding batch increases $b$ by one and carries over the cumulative number of jobs since that release. A batch of $q$ jobs starting at $x_y$ finishes at $x_y+qp=x_{y+q}$ on the same progression.

Let $W(j,z)$ denote the maximum total weight of a subset of the first $j$ jobs that can be completed by time $z$. The empty schedule has value zero, in particular $W(0,z)=0$. Since left-shifting places all completions on the grid, we may replace $z$ by the largest grid point not exceeding $z$. Below the grid only the empty schedule is feasible. Precompute the rank of each $x_t$ and the predecessor rank for $x_y-s$ by sorting and binary search. This costs $O(R n^2 L)$ time.

For $0\le k\le j\le n$ write $H(k,j,q)$ for the total weight of the $q$ heaviest jobs in $(k,j]$, defined for $0\le q\le j-k$. All entries are available in $O(n^3)$ time and space. Sort jobs once by decreasing weight and scan this list for every interval, accumulating the weights in it.

For example, let $p=2$, $s=5$ and $B=2$. Consider three jobs with windows $[0,6],[1,7],[2,8]$ and weights $3,1,2$, respectively. Only one batch fits. The optimal batch processes jobs 1 and 3 from time 2 to 6, attaining $H(0,3,2)=5$.

\begin{lemma}\label[lemma]{lem:dp}
\postdisplaypenalty=10000
For $j\in[n]$,
\begin{equation}\label{eq:dp}
 W(j,z)=\max\left\{W(j-1,z),\;
 \max_{k,y,t}
 \bigl\{W(k,x_y-s)+H(k,j,t-y)\bigr\}\right\},
\end{equation}
where the inner maximum ranges over all progressions $(x_0,\ldots,x_n)$ and indices $k,y,t$ satisfying
\begin{equation}\label{eq:conditions}
 0\le k<j,\quad 0\le y<t\le n,\quad 1\le t-y\le\min\{B,j-k\},\quad
 r_j\le x_y,\quad x_t\le\min\{z,d_{k+1}\}.
\end{equation}
We set $\max\varnothing=-\infty$.
\end{lemma}
\begin{proof}
The window tests make every job in $(k,j]$ eligible for the batch. The $t-y$ heaviest jobs can be appended to a predecessor without reusing a job. This proves feasibility of all candidates.

For the reverse inequality choose an optimum in order and start its batches earliest. If job $j$ is absent, the first term suffices. Otherwise it belongs to the last batch, whose endpoints $x_y,x_t$ lie on a common progression. Let $k+1$ be the least index in that batch. Earlier batches use only jobs in $[k]$ and finish by $x_y-s$. By induction on $j$, their weight is at most $W(k,x_y-s)$. Since the windows are agreeable, the two extreme indices certify the window tests. The last batch weighs at most $H(k,j,t-y)$, and $x_t\le z$. Hence the inner maximum in \eqref{eq:dp} is at least the optimum.
\end{proof}

The table $W$ has $n+1$ rows indexed by $j$ and $\card{\grid}=O(Rn^2)$ columns indexed by $z$. Fill the columns in increasing order of time. Start each column $z$ with a copy of the preceding column, using zeros for the first. This accounts for all schedules finishing before $z$. For each $j\in[n]$, maximize $W(j,z)$ over its current value and the terms of the inner maximum in \eqref{eq:dp} with $x_t=z$. These terms use only earlier columns since $x_y-s<z$. Finally, in increasing order of $j$, replace $W(j,z)$ by $\max\{W(j,z),W(j-1,z)\}$.

Enumerating all $Rn$ progressions, completion indices $t$, batch sizes $q=t-y$ and pairs $(j,k)$ takes $O(BRn^4)$ time. We save a factor of $n$ by finding the best split $k$ for all $j$ in one matrix search per progression, completion and batch size.

Fix a progression, a completion $x_t=z$ and a batch size $1\le q\le\min\{B,t\}$. Put $y=t-q$. Use rows $j\in[n]$ with $r_j\le x_y$ and columns $0\le k<n$ with $d_{k+1}\ge z$. Define
\[
 A_{j,k}=\begin{cases}
 W(k,x_y-s)+H(k,j,q), & \text{if } k\le j-q,\\
 -\infty, & \text{otherwise}.
 \end{cases}
\]
The maximum of row $j$ gives the contribution of this choice of $x_t$ and $q$ to $W(j,z)$.

A real matrix is anti-Monge if $A_{i,j}+A_{i',j'}\ge A_{i,j'}+A_{i',j}$ for $i<i'$ and $j<j'$. In every submatrix, the column indices of the leftmost row maxima are nondecreasing. For any matrix with this last property, called total monotonicity, SMAWK~\cite{smawk} finds all row maxima with attaining columns in $O(\text{rows}+\text{columns})$ entry queries and time given constant-time entries.

\begin{proposition}\label[proposition]{prop:size}
The recurrence can be evaluated in $O(B R n^3)$ time and $O(R n^3)$ space.
\end{proposition}
\begin{proof}
On finite entries of $A$, increasing $j$ by one gives a gain $\max\{0,w_{j+1}-\theta_{k,j}\}$, where $\theta_{k,j}$ is the current $q$th largest weight. This gain is nondecreasing in $k$, since shortening the interval cannot increase that order statistic. Summing gains gives the anti-Monge inequality for every finite rectangle. Finite entries form a prefix of each row, and this prefix grows with $j$. Suppose a later column strictly beats an earlier one in some row. Both entries are then finite in this and all later rows, so the anti-Monge inequality preserves the preference. Thus the matrix is totally monotone, even if some rows have no finite entries.

Each entry of $A$ is available in constant time. Thus SMAWK takes $O(n)$ time for each of $O(BRn^2)$ searches. Copying and scanning the columns of $W$ takes $O(n\card{\grid})=O(Rn^3)$ time in total. The tables $W$ and $H$ use $O(Rn^3)$ space.
\end{proof}

\section{Evaluating many batch sizes together}\label{sec:transfer}

We first show how to evaluate \eqref{eq:dp} for many batch sizes simultaneously, assuming that the window constraints are satisfied. \Cref{sec:group} shows how to enforce these constraints.

Let $I,J$ be nonempty intervals of prefix lengths with $\max I<\min J$, and let $Y,T$ be nonempty intervals of start and completion indices in one progression.

Suppose $P(k,y)$ on $I\times Y$ is either $-\infty$ or a number between zero and $\sum_{i\in[k]} w_i$. Compute on $J\times T$ the values
\begin{equation}\label{eq:transfer}
 D(j,t)=
 \max_{\substack{k\in I,\ y\in Y\\0\le t-y\le j-k}}
 \{P(k,y)+H(k,j,t-y)\}.
\end{equation}
We call $(k,y)$ the source and $(j,t)$ the target of a transition.

Put $a=\max I$ and $b=\min J$. For every $k\in I$ and $j\in J$, we have $k\le a<b\le j$, so $(k,j]$ contains the common core $(a,b]$ (\cref{fig:core}). Splitting at its endpoints separates the choice of jobs into three parts. The left interval $(k,a]$ depends only on the source index $k$, the right interval $(b,j]$ only on the target index $j$, and the core is common to all transitions.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=0.48cm,font=\small,outer sep=0pt]
  \foreach \lo/\hi/\name in {0/3.5/I,7.5/11/J}{
    \draw[|-|] (\lo,3.7) -- node[above] {$\name$} (\hi,3.7);
  }
  \node[ink,above] at (5.5,3.7) {common core $(a,b]$};
  \foreach \x/\markname in {3.5/a,7.5/b}{
    \draw[ink,densely dashed] (\x,3.6) -- (\x,0.45)
      node[below] {$\markname$};
  }
  \foreach \i/\leftend/\rightend in {1/0/7.5,2/1.7/11,3/3.5/9.3}{
    \begin{scope}[shift={(0,4-\i)}]
      \draw[black!65,line width=0.7pt] (\leftend,0) -- (\rightend,0);
      \draw[ink,line width=3pt] (3.5,0) -- (7.5,0);
      \draw[fill=white] (\leftend,0) circle[radius=1.7pt] node[left=2pt] {$k_{\i}$};
      \fill (\rightend,0) circle[radius=1.7pt] node[right=2pt] {$j_{\i}$};
    \end{scope}
  }
\end{tikzpicture}
\caption{Three transitions $(k_i,j_i)$ sharing the common core $(a,b]$.}\label{fig:core}
\end{figure}

\begin{lemma}\label[lemma]{lem:transfer}
All values in \eqref{eq:transfer}, together with a maximizing pair $(k,y)$ for each finite value, can be computed in $O(\card I\card Y+\card J\card T)$ time with constant-time entry access to $P$ and $H$.
\end{lemma}
\begin{proof}
For this calculation, replace each $-\infty$ in $P$ by $-\overline{W}$ and extend $H(i,j,q)$ to all integer $q$ by
\[
 \HH(i,j,q)=\begin{cases}
 \overline{W} q, & q<0,\\
 H(i,j,q), & 0\le q\le j-i,\\
 H(i,j,j-i)-\overline{W}\bigl(q-(j-i)\bigr), & q>j-i.
 \end{cases}
\]
We use three disjoint portions of $(k,j]$, so their combined possible weight and the source weight never exceed $\overline{W}-1$. Any choice with an invalid count or infeasible source consequently scores below zero. Every valid choice scores at least zero.

Use intermediate indices
\[
 U=\set{\min Y,\ldots,\max Y+\card I-1},\qquad
 V=\set{\min T-\card J+1,\ldots,\max T}.
\]
Compute
\begin{align}
 A(u)&=\max_{k\in I,\ y\in Y}\{P(k,y)+\HH(k,a,u-y)\},&
      &u\in U,\label{eq:left}\\
 C(v)&=\max_{u\in U}\{A(u)+\HH(a,b,v-u)\},&
      &v\in V,\label{eq:core}\\
 D'(j,t)&=\max_{v\in V}\{C(v)+\HH(b,j,t-v)\},&
      &(j,t)\in J\times T.\label{eq:right}
\end{align}
The numbers of jobs selected from the three intervals sum to $(u-y)+(v-u)+(t-v)=t-y$. Conversely any valid split is represented, since the first count is at most $\card I-1$ and the last at most $\card J-1$. For fixed counts the three choices of heaviest jobs are independent. Maximizing over splits gives the heaviest jobs in the union. Thus a nonnegative $D'$ equals $D$, and a negative $D'$ means $D=-\infty$.

Two matrix properties give the time bound.
\begin{enumerate}
\item For fixed $i,j$, the function $f(q)=\HH(i,j,q)$ has nonincreasing successive differences. These are $\overline{W}$ on the left, the weights in decreasing order in the middle, and $-\overline{W}$ on the right. Consequently the matrix with entries $f(v-u)$ is anti-Monge for increasing $v$ and $u$. Indeed, the gain from increasing $v$ is nondecreasing in $u$.
\item Index the rows by increasing counts $q$ and the columns by a chain of intervals $(i,j]$ under inclusion, from smallest to largest. The matrix with entry $\HH(i,j,q)$ in row $q$ and column $(i,j]$ is anti-Monge. The gain from increasing the count by one at a nonnegative count $q$ is the $(q+1)$st largest weight if available and $-\overline{W}$ otherwise. This gain can only increase as the interval grows. At negative counts the gain is always $\overline{W}$.
\end{enumerate}
Transposition and adding constants to columns preserve the inequality.

For \eqref{eq:left}, if $\card I\le\card Y$, fix each $k$ and search the matrix with rows $u$ and columns $y$, both increasing. Property~1 applies. Otherwise fix each $y$, use rows $u$ increasing and columns $k$ decreasing, and apply property~2. In either case take the best result for each $u$ across searches. Since $\card U=\card Y+\card I-1$, the total work is $O(\card I\card Y)$. For \eqref{eq:core}, property~1 gives a single search of cost $O(\card U+\card V)$. For \eqref{eq:right}, if $\card J\le\card T$, fix each $j$ and search rows $t$ against columns $v$, both increasing. Otherwise fix each $t$ and search rows $j$ increasing against columns $v$ decreasing, so the count $t-v$ increases across columns. This uses the transpose of property~2. The cost is $O(\card J\card T)$ since $\card V=\card T+\card J-1$. These bounds absorb the middle search. Each maximum can carry the attaining pair from the left search.
\end{proof}

More generally, we may replace $t-y$ in \eqref{eq:transfer} by $t-y-e$ for any fixed integer $e\ge0$. It suffices to replace $v-u$ in \eqref{eq:core} by $v-u-e$, which preserves the anti-Monge property.

\section{Grouping the window tests}\label{sec:group}

The deadline test in \eqref{eq:conditions} couples a source job index to an output time. The release test couples an output job index to a source time. We group these two pairs separately.

\begin{lemma}\label[lemma]{lem:rect}
Let $I,Z$ be index intervals of length at most $n+1$. Suppose the allowed $z\in Z$ for $i\in I$ satisfy $\ell(i)\le z<u(i)$ with both bounds nondecreasing. The allowed pairs partition into rectangles $I'\times Z'$ of intervals. Each index of either side belongs to only $O(L)$ rectangles. Given the bounds, construction takes $O((\card I+\card Z)L)$ time.
\end{lemma}
\begin{proof}
Recursively bisect $Z$ down to singletons, forming a binary tree of intervals. For each $i$, take the maximal nodes contained in its allowed interval (\cref{fig:rect}). They are disjoint and cover it. Only the two boundary paths have partially covered nodes, so at most two maximal nodes occur at each depth, apart from the root. For a fixed node $[c,d)$, the $i$ for which it is fully contained form an interval, by $\ell(i)\le c$ and $u(i)\ge d$. Remove the indices for which the parent is fully contained, leaving at most two intervals. Use each as $I'$ with that node as $Z'$. Each $z$ has one ancestor per depth and each ancestor participates at most twice. Binary search on the two sorted arrays locates the intervals at all nodes in the claimed time.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=5.2mm,y=-4.4mm,font=\footnotesize]
  \foreach \shiftx/\heading in {0/Allowed pairs,11/Partition by bisection of $Z$}{
    \begin{scope}[shift={(\shiftx,0)}]
      \node[font=\small] at (4,-1.35) {\heading};
      \foreach \i/\lo/\hi in {1/1/3,2/1/5,3/1/6,4/3/6,5/3/8,6/4/8}{
        \fill[ink!18] (\lo-1,\i-1) rectangle (\hi,\i);
        \node at (-0.5,\i-0.5) {$\i$};
      }
      \foreach \z in {1,...,8} \node at (\z-0.5,-0.5) {$\z$};
      \node at (-1.2,3) {$i$};
      \node at (8.5,-0.5) {$z$};
      \foreach \z in {0,...,8} \draw[black!35,thin] (\z,0) -- (\z,6);
      \foreach \i in {0,...,6} \draw[black!35,thin] (0,\i) -- (8,\i);
      \ifnum\shiftx>0
        \foreach \l/\r/\a/\b in {1/2/1/1,3/3/1/1,1/4/2/3,5/5/2/2,
                                 5/6/3/4,3/4/4/5,5/8/5/6,4/4/6/6}
          \draw[ink,line width=0.9pt] (\l-1,\a-1) rectangle (\r,\b);
      \fi
    \end{scope}
  }
\end{tikzpicture}
\caption{Partition of the allowed pairs into rectangles by recursive bisection of $Z$.}\label{fig:rect}
\end{figure}

\subsection{Evaluating the recurrence}\label{sec:prefix-recursion}

To evaluate \eqref{eq:dp}, we recursively bisect the prefix lengths $0,\ldots,n$. At an internal node let $I_0$ and $J_0$ be its left and right children.
\begin{enumerate}
\item Solve the left child recursively.
\item For every progression, evaluate the transitions in \eqref{eq:dp} from $k\in I_0$ to $j\in J_0$, updating $W(j,x_t)$.
\item Solve the right child recursively.
\end{enumerate}
At a leaf $j$, propagate from row $j-1$ if $j>0$ and take prefix maxima in time along row $j$. This finalizes the row. Indeed every pair $k<j$ occurs in step~2 exactly at its lowest common ancestor, after $k$ is final and before $j$ is finalized. Hence all source values in step~2 are final, regardless of their completion times.

For step~2, fix a progression $x_a=r+bs+ap$, $0\le a\le n$. Apply \cref{lem:rect} to each relation
\[
 \begin{array}{lll}
 k\in I_0, & 1\le t\le n, & x_t\le d_{k+1},\\
 j\in J_0, & 0\le y<n, & r_j\le x_y .
 \end{array}
\]
As $k$ increases, the allowed $t$ form a growing prefix. As $j$ increases, the allowed $y$ form a shrinking suffix. Pair every rectangle $I\times T$ from the first partition with every $J\times Y$ from the second. Every transition from $I\times Y$ to $J\times T$ satisfies both window constraints. Use \cref{lem:transfer} with
\[
 P(k,y)=W(k,x_y-s).
\]

When $B=n$, the case $t=y$ contributes $W(k,x_t-s)\le W(j-1,x_t)$. Thus propagation dominates this term and any candidate it might displace. For $B<n$ first partition $T\times Y$ by the band $t-B\le y<t$ using \cref{lem:rect} and apply the transfer separately to each resulting product.

\subsection{Work and storage}\label{sec:work}

For one pair of child intervals and one progression, the transfer bounds without the band $t-B\le y<t$ sum to
\begin{align*}
 &O\left(\sum_{I\times T}\sum_{J\times Y}
        (\card I\card Y+\card J\card T)\right)\\
 &\qquad =
 O\left(
 \Bigl(\sum_{I\times T}\card I\Bigr)\Bigl(\sum_{J\times Y}\card Y\Bigr)
 +\Bigl(\sum_{J\times Y}\card J\Bigr)\Bigl(\sum_{I\times T}\card T\Bigr)
 \right)
 =O\bigl((\card{I_0}+\card{J_0})nL^2\bigr).
\end{align*}
The last step uses the participation bounds of \cref{lem:rect}. If $B<n$, splitting $T\times Y$ repeats each of its indices $O(L)$ times. This increases the bound by a factor $O(L)$, including the time to form the band rectangles since $\card I,\card J\ge1$. Constructing the two original partitions takes $O(nL)$ per node and progression, also covered by the estimate.

At each recursion depth the sizes of the children sum to at most $n+1$. Thus one progression costs $O(n^2L^2)$ per depth for $B=n$ and $O(n^2L^3)$ for $B<n$. Summing over $O(L)$ depths and at most $Rn$ progressions gives $O(Rn^3L^{\lambda_B})$ time, since $\lambda_B=4-[B=n]$. The leaf scans cost $O(n\card\grid)$. The table, with one witness per entry, and the heaviest-weight sums use $O(R n^3)$ space. Process one progression and one rectangle pair at a time, discarding their temporary arrays before recursing.

\begin{proof}[Proof of \cref{thm:main}]
Both algorithms use the same reconstruction. Store the winning source row $k$, predecessor cutoff, endpoints, size and actual target row $j$ of the transition. Propagation copies this record without changing the target row. Starting at the last entry, take the heaviest $t-y$ jobs in its recorded $(k,j]$ and go to the predecessor. No earlier batch can use any of those jobs. Retaining the actual target row prevents skipped, possibly unreleased jobs from entering the reconstructed batch. Each nonempty transition decreases the row, and the extra scans fit the time bound. Reverse the result if needed. Choosing the faster of the two algorithms gives the stated bound.
\end{proof}

\section{Jobs outside the common order}\label{sec:extra}

Let $\ex$ be a deletion set of size $h$. We call its members exceptions and the remaining $m=n-h$ jobs ordinary jobs. The jobs outside a longest nondecreasing subsequence of $r_1,\ldots,r_n$ form a minimum deletion set. Renumber the jobs so that the ordinary jobs are $[m]$ in common order and $\ex=\{m+1,\ldots,n\}$. In this section, $H$ refers only to ordinary jobs. Use all $n$ jobs in the time grid. By \cref{lem:order}, we may assume that the selected ordinary jobs appear in common order, without imposing any order on the exceptions.

For $S\subseteq\ex$, let $W_S(j,z)$ be the maximum total weight of ordinary jobs selected from $[j]$ in a schedule completing by $z$ and containing exactly the exceptions in $S$. Initialize $W_\varnothing(j,z)=0$ and $W_S(j,z)=-\infty$ for $S\ne\varnothing$. For $z<\min\grid$, these initial values are final, since only the empty schedule is feasible. Maximize $W_S(m,\max\grid)+\sum_{i\in S}w_i$ over feasible subsets $S$ to obtain the answer.

\paragraph{Selecting the exceptions in one batch.}
The set of exceptions eligible for a batch starting at $x_y$ and finishing at $x_t$ is
\[
 Q(y,t)=\{i\in\ex:[x_y,x_t]\subseteq[r_i,d_i]\}.
\]
Fix $k,y$ and let $e$ count the exceptions in the last batch. Let $P_{S,e}(k,y)$ be the maximum of $W_{S\setminus A}(k,x_y-s)$ over all $e$-element subsets $A$ of $S\cap Q(y,t)$. The set $A$ contains the exceptions assigned to the last batch. As $t$ decreases, $Q(y,t)$ only grows. Start with an empty eligibility set, $P_{S,0}(k,y)=W_S(k,x_y-s)$ and $P_{S,e}(k,y)=-\infty$ for $e>0$. For each newly eligible job $i$, update the entries for all $S$ containing $i$ and all $1\le e\le\min\{B,h\}$ by
\begin{equation}\label{eq:pack}
 P_{S,e}(k,y)\gets\max\{P_{S,e}(k,y),P_{S\setminus\{i\},e-1}(k,y)\}.
\end{equation}
The two terms correspond to omitting or including $i$ in $A$. The update works in place since entries indexed by sets omitting $i$ do not change. Retain an attaining predecessor subset for each finite entry. Each of the $h$ jobs enters at most once, so all insertions together take $O(2^h(h+1)^2)$ time per $(k,y)$.

\paragraph{Updates with ordinary jobs.}
Run the prefix recursion of \cref{sec:prefix-recursion} on $0,\ldots,m$, finalizing all subsets together in each row. For each progression, split its completion indices into at most $h+1$ consecutive intervals on which $\{i\in\ex:d_i\ge x_t\}$ is constant. On such an interval $Q(y,t)$ depends only on $y$. Since the source rows are final in step~2, process the intervals from last to first, updating the tables by \eqref{eq:pack} for each $k\in I_0$ and each start index. Restrict the deadline partition to this completion interval. For each $(S,e)$, run the same rectangle algorithm with source $P_{S,e}$ and offset $e$ as described after \cref{lem:transfer}. The $e$ exceptions leave $t-y-e$ places for ordinary jobs, which contribute $H(k,j,t-y-e)$. A transfer selecting no ordinary jobs represents a feasible batch of exceptions if $t>y$ and is redundant if $t=y$.

\paragraph{Updates with no ordinary jobs.}
If the final batch contains only exceptions, its predecessor may use ordinary job $j$ itself. This requires a separate update with $k=j$. At leaf $j$, sweep the grid in increasing order, propagating from the preceding grid point and, for $j>0$, the preceding row. At each grid point consider every representation $x_y$ of that point as a start. The values at $x_y-s$ are now final, even for $s=0$. For $e=\min\{h,B,n-y\},\ldots,1$, insert the newly eligible jobs for $t=y+e$ by \eqref{eq:pack} and use $P_{S,e}(j,y)$ as a candidate for $W_S(j,x_t)$ for every $S$. All targets lie strictly after $x_y$.

\paragraph{Evaluating batch sizes separately.}
Alternatively, sweep the grid in increasing order of start time. At each point first propagate from the preceding grid point and through all prefixes in increasing order. Every batch finishing here started earlier, so the source values at $x_y-s$ are final for each start $x_y$ at this point. For each such representation, consider sizes $q=\min\{B,n-y\},\ldots,1$ in decreasing order. Set $t=y+q$ and update \eqref{eq:pack} for every prefix $k$ as exceptions become eligible.

Fix $S$ and $0\le e\le\min\{q,h\}$. For $e=q$ use $P_{S,q}(j,y)$ directly as a candidate for $W_S(j,x_t)$ for every $j$. Otherwise apply \cref{prop:size} with the same window tests at $x_y,x_t$ and entries
\[
 P_{S,e}(k,y)+H(k,j,q-e).
\]
Omit columns with infeasible sources and set entries with $j-k<q-e$ to $-\infty$. The source term is constant within each column, so the same total monotonicity argument applies.

\begin{proof}[Proof of \cref{thm:extra}]
The predecessor uses ordinary jobs from $[k]$ and exceptions from $S\setminus A$, while the last batch uses ordinary jobs from $(k,j]$ and exceptions from $A$. No job is repeated. If the last batch contains ordinary jobs, the window tests $r_j\le x_y$ and $x_t\le d_{k+1}$ ensure that every job in $(k,j]$ is eligible, since the ordinary jobs have agreeable windows. The exceptions in $A$ are eligible by the definition of $Q(y,t)$. The predecessor cutoff $x_y-s$ ensures the required setup time. Thus every transition is feasible. Conversely, start an ordered optimum earliest. If the final batch contains ordinary jobs, take $j$ to be the largest ordinary index there, using skips for larger unused indices, and $k+1$ to be the smallest. Its exceptional members are covered by \eqref{eq:pack}. Replacing its ordinary members by the appropriate heaviest jobs does not reduce its value. If the final batch contains no ordinary jobs, both methods use the update with $k=j$. This proves optimality by induction. A witness additionally records the predecessor subset. The difference of the two subsets supplies the actual exceptional members. Each predecessor decreases either the prefix length or the subset size.

For the separate searches put $c=\min\{B,h\}$. At each start representation, \eqref{eq:pack} needs only levels $0,\ldots,c$. Inserting at most $h$ jobs over all prefixes costs $O(2^h(c+1)(h+1)n)$ time. Each of the $B$ possible sizes requires at most $2^h(c+1)$ linear searches or scans. Since $(c+1)(B+h+1)=O(B(h+1))$, the $O(Rn^2)$ start representations cost $O(2^h(h+1)BRn^3)$ time in total, including propagation. The $O(2^h(c+1)n)$ temporary entries are reused at the next start.

For the grouped method, preparing all sources at an internal node for one progression costs $O(2^h(h+1)^2\card{I_0}n)$ over all completion intervals. There are at most $h+1$ intervals and at most $2^h(h+1)$ pairs $(S,e)$ per interval. Thus the analysis of \cref{sec:group} gives $O(2^h(h+1)^2 R n^3 L^{\lambda_B})$ time for all internal nodes. Each leaf has $O(Rn^2)$ start representations. For each, the insertions and updates to later cutoffs take $O(2^h(h+1)^2)$ time, so all leaves fit the same bound. For one completion interval and progression, the temporary source arrays use $O(2^h(h+1)n^2)$ space. Since $h\le n$, they fit alongside the $O(2^h R n^3)$ table and witnesses.
\end{proof}

\section{Arbitrary windows}\label{sec:base}

We now drop the common-order assumption. Write $M=Rn^2$. We assume that the max-plus product $(X\otimes Y)_{ij}=\max_\ell(X_{i\ell}+Y_{\ell j})$ of two square matrices of order $m$ with finite real entries takes $O(m^\alpha)$ time, $8/3\le\alpha\le3$. Direct evaluation gives $\alpha=3$. The lower bound on $\alpha$ serves only to absorb the cost of the remaining operations into the product bounds. Every finite factor entry in our scheduling products lies in $[0,\overline{W}-1]$. For these products replace $-\infty$ by $-2\overline{W}$ and convert negative outputs back to $-\infty$. Negating inputs and outputs converts min-plus products to max-plus.

Recall that $K$ is the maximum size of a set of jobs in which one job's window strictly contains all the others. Since jobs are ordered by $(d_i,r_i)$,
\[
 X_i=\set{j<i:r_j>r_i}=\set{j\in[n]:[r_j,d_j]\subseteq(r_i,d_i)}.
\]
Counting job $i$ itself gives $1+|X_i|\le K$.

\begin{lemma}\label[lemma]{lem:edf}
There is an optimum in which every batch starts as early as its members and predecessor permit, and every selected $i$ in a batch starting at $u$ has the following property. Each selected $j<i$ in a strictly later batch satisfies $r_j>u$.
\end{lemma}
\begin{proof}
Choose an optimum minimizing the sum of the selected jobs' start times. If a batch starting at $u$ contains job $i$ and a selected job $j<i$ with $r_j\le u$ is scheduled in a later batch, exchange the two jobs. Job $j$ is available at $u$, and job $i$ meets its deadline in the later batch since $d_j\le d_i$. Each exchange preserves the batch sizes and start times and reduces the number of inversions in batch order. Once no such exchange is possible, the required property holds. No batch can start earlier, by minimality of the sum of start times.
\end{proof}

Extend the grid $\grid$ of \cref{sec:dp} to $0\le b\le n$, so that it also contains the availability time (completion plus $s$) of the last batch. By \cref{lem:edf}, we may start each batch as early as possible. The grid argument of \cref{sec:dp} applies unchanged, since it does not require agreeable windows. Thus $\card\grid=O(M)$. A candidate batch $\beta=(u,v)$ starts at $u$, contains $v\in[B]$ jobs and completes at $c_\beta=u+vp$. The machine becomes available again at $A_\beta=c_\beta+s$. We consider only candidates with $u,c_\beta,A_\beta\in\grid$, of which there are $O(MB)$.

\paragraph{Dynamic programming with boundary batches.}
We consider subproblems in which two batches, called the left and right boundary batches, are fixed. We may schedule jobs between them and assign some jobs to the right boundary batch. The left boundary batch is already full.

The left boundary $a$ specifies the start $u_a$ of the preceding batch and the time $A_a$ at which the machine becomes available again. The right boundary $(b,D,q)$ specifies a batch of size $v$ starting at $b$ and completing at $D$, with exactly $q$ positions to be filled by the subproblem, $0\le q<v$. The other $v-q$ positions are filled outside the subproblem. Either boundary may be absent, represented by a dummy with $u_a=A_a=-\infty$ on the left or $(b,D,q)=(+\infty,+\infty,0)$ on the right.

Let $P_k(a;b,D,q)$ denote the maximum total weight of jobs selected from $[k]$ with release dates strictly after $u_a$. Exactly $q$ selected jobs must occupy the right boundary batch. The remaining selected jobs must be scheduled in interior batches, each a candidate $\beta$ with $u\ge A_a$ and $A_\beta\le b$. For $A_a>b$ the entry has value $-\infty$. Otherwise $P_0$ is zero for $q=0$ and $-\infty$ for $q>0$.

At job $k$ retain $P_{k-1}$. For $u_a\ge r_k$ this is the only alternative. Otherwise try placing $k$ in the right batch if $q>0$, $r_k\le b$, $D\le d_k$, adding $w_k$ to the entry with $q-1$. Alternatively, place job $k$ in an interior batch $\beta=(u,v)$ and split the subproblem at that batch, obtaining the candidate value
\begin{equation}\label{eq:split}
 w_k+\max_{\beta=(u,v):\ r_k\le u,\ c_\beta\le d_k}
 \left(P_{k-1}(a;u,c_\beta,v-1)+P_{k-1}(\beta;b,D,q)\right).
\end{equation}
The left entry finishes with $v-1$ jobs at $u$ and adding $k$ fills the batch. The right entry uses jobs released strictly after $u$, so the choices are disjoint. The boundary tests enforce both setup gaps. Conversely, in a schedule satisfying \cref{lem:edf}, if job $k$ is in an interior batch, every job of smaller index scheduled later was released strictly after that batch started. This gives the two entries. The exchange argument applies to fixed boundaries and fixed candidate batches, since it changes neither. The two dummy boundaries therefore give the optimum.

We now show how to evaluate this specialization of Baptiste's recurrence~\cite[Section 3]{bap} efficiently. Expression~\eqref{eq:split} is a max-plus product. Mask ineligible columns of the first factor with $-\infty$ and ignore output rows with $u_a\ge r_k$. For $N=O(MB)$ the dimensions are at most $N\times N$ and $N\times NB$. Use $O(B)$ square products per job, giving $O(nB(MB)^\alpha)$ time. This is $O(n^{2+4\alpha})$ in the worst case. Storing values at every layer allows witnesses to be recovered by rescanning the candidate batches at the visited entries. Each split or placement assigns one job, and at most $n$ consecutive steps can omit a job.

\section{Processing a block of deadlines}\label{sec:block}

\begin{theorem}\label{thm:block}
Let $M=Rn^2$ and suppose that max-plus products of order $m$ take $O(m^\alpha)$ time for some $8/3\le\alpha\le3$. For arbitrary windows and any maximum batch size $B$, an optimal schedule can be constructed in $O(nB^{(\alpha-1)/2}(MB)^\alpha)$ time and $O(n(MB)^2\sqrt B)$ space beyond product workspace.
\end{theorem}

Compared with processing one deadline prefix at a time, grouping saves a factor of $B^{(3-\alpha)/2}$. Since $M\le n^3$ and $B\le n$, the time is $O(n^{(1+9\alpha)/2})$. The finite-real product bounds in Liu~\cite[Theorem 1.1]{liu} give $O(n^{13.34705})$ deterministic time or $O(n^{13.34435})$ expected Las Vegas time.

We process consecutive blocks of $O(\sqrt B)$ jobs in deadline order. For batches completing by the earliest deadline in a block, the deadlines of the new jobs are immaterial. We can therefore insert these jobs in release order. All splits in \eqref{eq:split} then share the same right factor, allowing us to combine several matrix products into one. We choose the block boundaries so that only a small number of columns for later batches require individual updates.

\subsection{Processing a block}\label{sec:block-update}

For a right boundary batch $\gamma$, write $P(a;\gamma,q)$ for $P(a;u_\gamma,c_\gamma,q)$. We view $P$ as a matrix with rows indexed by $a$ and columns by $(\gamma,q)$. If $v_\gamma>0$, we call the largest permissible count $q=v_\gamma-1$ its \emph{top count}. Let $N=\Theta(MB)$ bound the number of possible boundaries on either side, including the dummies. Thus $P$ has at most $N$ rows and $NB$ columns. Let $\ell$ be the smallest power of two at least $\sqrt B$. We will process $O(n/\ell)$ blocks of jobs at cost $O((N\ell)^\alpha)$ each.

For a deadline $d$, let $f(d)$ count the non-dummy columns $(\gamma,q)$ with $c_\gamma\le d$. Group consecutive jobs by $\lfloor f(d_i)/(N\ell)\rfloor$ and subdivide each group into blocks of at most $\ell$ jobs. Since $f\le NB$ and $B\le n$, there are $O(1+B/\ell+n/\ell)=O(n/\ell)$ blocks.

Fix a block of $b_0$ jobs, with smallest and largest deadlines $\delta_-,\delta_+$. Let $P^0$ be the entire table at the start of the block. We call a non-dummy batch $\gamma$ and its columns $(\gamma,q)$ \emph{early} if $c_\gamma\le\delta_-$. Let $\Gamma$ consist of all columns $(\gamma,q)$ with $\delta_-<c_\gamma\le\delta_+$, the columns $(\gamma,0)$ with $c_\gamma>\delta_+$, and the dummy column. By construction $|\Gamma|=O(N\ell)$. For $c_\gamma>\delta_+$ every positive count still has value $-\infty$ at the end of the block.

We update the table in two passes. The first processes the jobs in deadline order, using \eqref{eq:split} for the columns in $\Gamma$ and for a decreasing set of early columns. After $j$ jobs we keep the top count and the $b_0-j$ counts just below it, stopping at zero, for every early batch. A right placement needs at most one count lower at the preceding step. A split needs the same right boundary column and the top count of a batch completing by $\delta_+$. We retain this count for every early batch. Otherwise it belongs to $\Gamma$. There are $O(N\ell)$ columns per step, so the cost of the pass is $O(N^\alpha\ell^2)$.

The second pass prepares the full update of the early columns. All completions in the corresponding subproblems are at most $\delta_-$. We can therefore give every new job deadline $\delta_-$ and insert these jobs after the old jobs in order of nondecreasing release. This changes no optimal value. The exchange argument in \cref{lem:edf} permits this tie rule. Number the new jobs $1,\ldots,b_0$ in this order. For $1\le i\le b_0$, let $P^i$ denote the early columns after $i$ insertions.

In a split at job $i$, all earlier new jobs were released by $r_i\le u_\beta$. None can enter the right subproblem, so its entry is precisely $P^0(\beta;\gamma,q)$. In this order we repeat the top-count calculation for the early batches alone, saving
\[
 C_i(a,\beta)=w_i+P^{i-1}(a;\beta,v_\beta-1)
 \quad\text{if }u_a<r_i\le u_\beta\text{ and }c_\beta\le \delta_-,
\]
and $-\infty$ otherwise. This costs another $O(N^\alpha\ell^2)$ operations.

Write $z_\gamma$ and $g_a$ for the numbers of new releases at most $u_\gamma$ and $u_a$, respectively, counting jobs. Let $H(i,z,t)$ be the total weight of the $t$ heaviest new jobs in $(i,z]$, with value $-\infty$ for an invalid count.

\begin{lemma}\label[lemma]{lem:early}
Fix an early column $(\gamma,q)$ and put $z=z_\gamma$. For each row $a$, the updated entry $P^{b_0}(a;\gamma,q)$ is the maximum of
\begin{align}
 &\max_{0\le t\le q}
   \bigl(P^0(a;\gamma,q-t)+H(\min\{g_a,z\},z,t)\bigr),\label{eq:nosplit}\\
 &\max_{\substack{1\le i\le z,\,\beta\\0\le t\le q}}
   \bigl(C_i(a,\beta)+P^0(\beta;\gamma,q-t)+H(i,z,t)\bigr).
   \label{eq:convolution}
\end{align}
\end{lemma}
\begin{proof}
Unfold the recurrence backwards at the right boundary batch $\gamma$ until the first split or the start of the block. With no split, new jobs enter only the terminal batch. Those released after $u_a$ and by $u_\gamma$ have indices in $(\min\{g_a,z\},z]$, giving \eqref{eq:nosplit}. If the first split encountered is at job $i$, then $C_i$ enforces $u_a<r_i$. Every subsequent job in release order passes this test. A finite right entry implies $u_\beta<u_\gamma$, so $i\le z$ and exactly the jobs in $(i,z]$ are available for the subsequent terminal placements. The other positions come from the fixed right factor. This proves \eqref{eq:convolution} in both directions.
\end{proof}

\subsection{Evaluating the block recurrence}

We first tabulate the rewards $H$ in $O(\ell^3)$ time by a weight-ordered scan per interval. Evaluate \eqref{eq:nosplit} by direct scans in $O(N^2B\ell)$ time. In \eqref{eq:convolution}, for $i=z$ only $t=0$ is legal. Group the columns by $z$ and multiply the corresponding $C_z$ by the restricted $P^0$, omitting $z=0$. This costs $O(N^\alpha(\ell+B))$ by tiling.

To handle all pairs $i<z$, bisect $1,\ldots,\ell$ recursively, ignoring unused indices above $b_0$. Each pair $i<z$ lies in opposite children $I,J$ of a unique node. At a node of length $l$, put $m=\max I$ and split the reward at $m$, using
\[
 H(i,z,t)=\max_{d+e=t}\{H(i,m,d)+H(m,z,e)\}.
\]
For $0\le d\le l$ and columns with $z_\gamma\in J$, use the three steps
\begin{align*}
 X(a,\beta,d)&=\max_{i\in I}\{C_i(a,\beta)+H(i,m,d)\},\\
 Y(a,\gamma,q)&=\max_{\beta,\,0\le d\le l}
             \{X(a,\beta,d)+P^0(\beta;\gamma,q-d)\},\\
 Z(a,\gamma,q)&=\max_{0\le e\le l}
             \{Y(a,\gamma,q-e)+H(m,z_\gamma,e)\}.
\end{align*}
Out-of-range arguments give $-\infty$. Take the best $Z$ over the nodes. Forming $X$ costs $O(N^2l^2)$ per node, hence $O(N^2\ell^2)$ overall. Each column participates at most once per level, so forming $Z$ costs $O(N^2B\ell)$ overall.

It remains to compute $Y$ for all counts at a node by a single max-plus product. Write $q=q_0+u$ with $q_0$ a multiple of $l$ and $0\le u<l$. Use rows $(a,u)$, inner indices $(\beta,v)$ for $-l\le v<l$, and columns $(\gamma,q_0)$ for $z_\gamma\in J$ and $0\le q_0<v_\gamma$. The two factors have entries
\[
 X(a,\beta,u-v)\qquad\text{and}\qquad P^0(\beta;\gamma,q_0+v).
\]
Setting $d=u-v$ shows that the product gives precisely $Y$, ignoring outputs beyond the top count. If there are $w_J$ columns, squares of side $Nl$ give cost $O((Nl)^\alpha(1+w_J/(Nl)))$.

At length $l$ there are $\ell/l$ nodes and their $J$ intervals are disjoint. Thus $\sum_J w_J\le N(1+B/l)$. The cost for this length is
\[
 O\bigl(N^\alpha(\ell l^{\alpha-1}+B l^{\alpha-2})\bigr).
\]
The sum over lengths is $O((N\ell)^\alpha)$ because $\alpha>2$ and $B\le\ell^2$. The direct scans cost $O(N^2 B\ell)=O((N\ell)^{8/3})$ since $B\le\ell^2$ and $\ell=O(\sqrt N)$.

\begin{proof}[Proof of \cref{thm:block}]
The first pass computes the columns in $\Gamma$. The second supplies the left factors $C_i$ for the early columns, which we update by \cref{lem:early}. The remaining entries stay at $-\infty$. Thus each block produces the complete table for the next block. Since $\alpha\ge8/3$, both passes and the update together cost $O((N\ell)^\alpha)$ per block. Summing over $O(n/\ell)$ blocks gives $O(nN^\alpha B^{(\alpha-1)/2})$ time.

Keep the complete table at each block boundary and the two passes' retained entries at each step. This uses $O(nN^2\ell)$ space beyond product workspace. At a visited full early entry rescan \eqref{eq:nosplit} and \eqref{eq:convolution}, listing the chosen terminal jobs. A split continues at a saved top entry and a preceding block entry. For the other entries rescan the ordinary recurrence. Each branch goes to earlier steps, and every split accounts for a new job. At most $O(n^2)$ entries are visited, with $O(N\ell^2)$ operations per entry. \end{proof}

\section{A bound in terms of attainable weights}\label{sec:jumps}

There is an independent way to speed up \eqref{eq:split} when the number of subset weights is small. Recall that $M=Rn^2$. Let $D_0$ be the number of distinct deadlines in the chosen orientation and put
\[
 \Delta=\min\left\{M,\left|\left\{\sum_{i\in S}w_i:
                      S\subseteq\{1,\ldots,n\}\right\}\right|\right\}.
\]
The algorithm need not compute $\Delta$.

\begin{theorem}\label{thm:jumps}
An elementary algorithm constructs an optimum in $O(n R D_0 B M(M+B\Delta^2))$ time. In particular the bound is $O(n^{10})$ for equal weights and $O(n^{12})$ for at most two distinct weights.
\end{theorem}
\begin{proof}
Separate a left boundary into a release rank $\rho$ and machine availability $A$. Separate a right boundary into start $b$, the number $e$ of distinct deadlines strictly below its completion, and its reserved count $q$. Let $A$ and $b$ range over the grid, including the two dummy values. We evaluate the recurrence for all parameter combinations, including those that do not correspond to actual boundary batches. This allows us to vary $A$ and $b$ independently. Entries corresponding to actual batches or dummies depend only on such entries.

For fixed $\rho,e,q$, the table is nonincreasing in $A$ and nondecreasing in $b$. This holds initially and follows by induction, since every candidate inherits the two monotonicities and the test $r_k\le b$ only becomes easier at larger $b$. Each finite entry is a subset weight even for artificial parameters. Indeed, every selected job has release rank greater than $\rho$ and release date at most $b$. Thus the two sides of a split select disjoint sets of jobs.

Fix $k$ and a candidate batch $\beta$. For each allowed $\rho$ read the left factor of \eqref{eq:split} as a function of $A$. For each $e,q$ read the right factor as a function of $b$. Keep the last index of each finite run of equal values on the left and the first such index on the right. Each list has length $O(\Delta)$. For every pair of retained indices mark their candidate score at the corresponding output entry. This costs $O(RD_0 B\Delta^2)$ operations per candidate batch.

After processing all candidate batches, take maxima towards earlier $A$ and later $b$ by two scans. Every term is recovered, since the endpoints of its two runs have the same values. Propagating a mark farther is valid by monotonicity. Include the skip and terminal-placement alternatives by an ordinary scan. The lists for all candidate batches are obtained by scanning the preceding table along both axes once, indexing each list by its fixed coordinates. For batch $\beta$ we use the lists in which $\beta$ is the right or left boundary. Thus all scans together cost $O(RD_0BM^2)$ per layer. Summing over $O(MB)$ candidate batches in each layer gives the claim. Keeping all layers permits the same recovery as before. Equal weights give at most $n+1$ sums, and two weights give at most $(n+1)^2$ sums.
\end{proof}

\section{Exploiting bounded containment}\label{sec:local}

The right subproblem in \eqref{eq:split} has fewer than $K$ jobs. We first solve many such subproblems together by applying the deadline blocks of \cref{sec:block} on smaller grids. We then combine the resulting local tables with the prefix dynamic program of \cref{sec:dp}.

\begin{theorem}\label{thm:trade}
Let $\nu=\min\{R,K\}$ and $C=\min\{B,K\}$. An optimal schedule can be constructed in
\[
 O\bigl(nM(\nu^{\alpha-1}K^{2\alpha-2}C^{(3\alpha-1)/2}+K^2 C L^{\lambda_B})\bigr)
\]
time and $O(nM\nu K^2 C^{5/2})$ space in addition to product workspace.
\end{theorem}

For fixed $K$ the time is $O(Rn^3L^{\lambda_B})$. For $K=n$ we have $\nu=R$ and $C=B$, so the first term becomes $nB^{(\alpha-1)/2}(MB)^\alpha$ and dominates the second. This recovers \cref{thm:block} for every choice of the maximum batch size $B$.

Consider the split in \eqref{eq:split} for $k=i$. Let the batch containing job $i$ start at $u$ and leave the machine available at $A$. The candidates for the right subproblem are
\[
 J=\set{j<i:r_j>u}\subseteq X_i.
\]
Let $\rho(u)$ be the number of distinct releases at most $u$. For $\rho\in[R]$ write $a_\rho$ for the $\rho$th smallest distinct release date and $i_\rho=\max\set{i:r_i\le a_\rho}$. Then
\[
 J_\rho=\set{j<i_\rho:r_j>a_\rho}\subseteq X_{i_\rho}.
\]
Since $r_i\le u$, we have $i\le i_{\rho(u)}$. Thus $J$ is the prefix of $J_{\rho(u)}$ ending just before $i$ in deadline order. Write $P(A,J;b,D,q)$ for the best weight on $J$ with interior batches starting no earlier than $A$ and leaving the machine available by $b$, and exactly $q$ jobs with release at most $b$ and deadline at least $D$ assigned to the right batch. The right batch has prescribed start $b$ and completion $D\ge b$. Set the value to $-\infty$ if $A>b$ or no assignment exists.

\subsection{Shared grids}

Group the ranks $\rho$ by the value of $\lfloor\card{\set{j:r_j\le a_\rho}}/K\rfloor$. There are $O(n/K)$ groups, each containing at most $\nu$ ranks. Let $Q$ be the union of the sets $J_\rho$ in one group. Then $|Q|<2K$. Let $\rho_1$ and $\rho_2$ be the smallest and largest ranks in the group. Since $i_\rho$ is nondecreasing, every job in $Q\setminus J_{\rho_2}$ has release date in $(a_{\rho_1},a_{\rho_2}]$. By construction, there are fewer than $K$ such jobs.

Independently, group the availability times $A\in\grid$ as follows. Choose one representation $A=r+xp+ys$ for each $A$ and partition the values of each parameter into consecutive groups of size $K$, except possibly the last. This gives $O(M/(\nu K^2))$ availability groups. Take all pairs of a rank group and an availability group.

For one pair, form a local grid $\mathcal D$ as follows.
\begin{itemize}
\item In the availability group extend each coefficient interval for $x,y$ by $2K$ integers at its upper end. Include all the resulting points $r+xp+ys$.
\item For each release $r$ in $Q$ include $r+xp+ys$ for integers $0\le x,y\le 2K$.
\end{itemize}
The grid has $O(\nu K^2)$ points since $Q$ has at most $2\nu$ distinct releases. By the earliest-start argument of \cref{sec:dp}, every interior start, completion or availability is obtained from $A$ or a release in $Q$ by adding at most $|Q|$ processing times and $|Q|$ setups. Thus all these times lie in $\mathcal D$.

\subsection{Processing one pair of groups}\label{sec:tile}

Run the algorithm of \cref{sec:block} on $Q$ in deadline order, with $N=\Theta(\nu K^2 C)$ and block length $O(\sqrt C)$. Use as interior candidates the batches of size at most $\min\{B,2K\}$ whose start, completion and availability lie in $\mathcal D$. Add the following boundary rows and columns.
\begin{itemize}
\item If $B\ge K$, include the row $(u_a,A_a)=(a_\rho,A)$ for every rank and availability in this pair with $A\ge a_\rho$. If $B<K$, for each $A$ include the $B$ possible rows $(A-s-vp,A)$, $1\le v\le B$.
\item Round $b$ down to the largest grid point $\bar b\le b$ in $\mathcal D$ and $D$ up to the least deadline $\bar D\ge D$ in $Q$. This preserves all tests since the grid contains all releases in $Q$ and all interior availabilities. If either value is missing, no positive count is feasible. Include $(\bar b,+\infty,0)$ for every grid point, since $D$ is irrelevant at count zero. For $B\ge K$, take every pair with $\bar b\le\bar D$. For $B<K$, take only pairs arising from $D=b+vp$, $1\le v\le B$. Include counts $0\le q<C$ for each pair.
\end{itemize}
For $B<K$ and fixed $v$, the rounded pair changes only when $b$ reaches a grid point or passes a deadline of $Q$ shifted by $-vp$. Sweeping these events and the intervals between them gives $O(\nu K^2)$ pairs per size. For $B\ge K$ there are $O(K)$ deadline choices per grid point. Thus in both cases there are $O(N)$ right boundaries before counting $q$, and at most $O(C)$ rows per availability, hence $O(N)$ rows.

The extra boundaries never serve as interior batches. The proof of \cref{thm:block} uses only $A_a\ge u_a$ on the left, $b\le D$ on the right, and consecutive counts starting at zero. It applies with $O(K)$ jobs and $O(C)$ counts, including the extra columns in the grouping by deadlines. In particular, the release order used in \cref{lem:early} remains valid. Retain every block boundary table and the intermediate entries of the two passes. For all pairs the total time is
\[
 O\left(\frac{nM}{\nu K^3}\cdot K C^{(\alpha-1)/2}N^\alpha\right)
 =O\bigl(nM\nu^{\alpha-1}K^{2\alpha-2}C^{(3\alpha-1)/2}\bigr).
\]
The retained tables use $O((nM/(\nu K^3))K\sqrt C N^2)=O(nM\nu K^2 C^{5/2})$ space. We handle prefixes ending inside a block in \cref{sec:prep}.

\subsection{Combining the prefix and the local tables}\label{sec:root}

With agreeable windows, we could assume that the job with the largest selected index occurs in the last batch. For arbitrary windows, smaller-indexed jobs may follow that batch. By \cref{lem:edf}, fewer than $K$ jobs are candidates to do so. We extend the prefix dynamic program of \cref{sec:dp} using the local tables of \cref{sec:tile} to accommodate these jobs. We use the original progressions of \cref{sec:dp} for batch starts and completions, and the extended grid for availability times.

A record $\mathcal T_j(\eta,A)$ represents a schedule of jobs from $1,\ldots,j$, ending with a batch containing $j$ and with availability $A$. If that batch starts at $u$, set
\[
 E_j(u)=\set{k<j:r_k>u},\qquad \eta=|E_j(u)|.
\]
We have $\eta<K$ since $r_j\le u$. Given $j,\eta$, the set consists of the $\eta$ largest releases among indices below $j$, so the exact start is not needed to identify it. Keep a maximizing record at each key.

A second table $Z_i(b,D,q)$ supplies a predecessor for a batch starting at $b\in\grid$, ending at $D\in\grid$, with $q$ of its jobs already assigned. We need $0\le q<C$. Initialize $Z_0(b,D,0)=0$ and $Z_0(b,D,q)=-\infty$ for $q>0$. At $i\ge1$ take the maximum of
\begin{equation}\label{eq:source}
 \mathcal T_i(\eta,A)+P(A,E;b,D,q)
\end{equation}
over records $\mathcal T_i(\eta,A)$, using the set $E$ determined by $i,\eta$. It is a prefix of $J_{\rho(u)}$ for the recorded start $u$. The local entry includes any work between the two batches. At $q=0$ also take $Z_{i-1}(b,D,0)$, so this case allows any earlier prefix. It does not depend on $D$. The final answer is $Z_n(\max\grid,\max\grid,0)$.

For $E$ a set of excluded indices let $H_E(i,j,z)$ be the total weight of the $z$ heaviest jobs in $(i,j]\setminus E$, defined for $0\le z\le |(i,j]\setminus E|$. To update $\mathcal T_j$, choose $0\le i<j$, a progression, $0\le y<t\le n$ and a count $q$ as above. Require
\begin{equation}\label{eq:window}
 t-y\le B,\qquad r_j\le x_y,\qquad x_t\le d_{i+1}.
\end{equation}
With $E=E_j(x_y)$, $\eta=|E|$, offer
\begin{equation}\label{eq:root}
 \mathcal T_j(\eta,x_t+s)\ \gets\
 Z_i(x_y,x_t,q)+w_j+H_E(i,j-1,t-y-q-1)
\end{equation}
whenever the count is defined. An offer retains the larger of the old and new values. In particular the count may be zero. Here and below an empty maximum gives no record.

For example, take $p=1$, $s=2$, $B=3$. The four triples $(r_i,d_i,w_i)$ are $(3,6,7)$, $(0,7,4)$, $(3,8,8)$ and $(3,9,6)$. Run job $2$ at $[0,1)$ and the others at $[3,6)$. The record $\mathcal T_2(1,3)$ has the set $E=\set 1$. In $Z_2(3,6,1)$, the local table assigns job $1$ to the next batch. For $j=4$ the remaining count in \eqref{eq:root} is one. The heaviest-weight term supplies job $3$, giving the total $25$.

\begin{lemma}\label[lemma]{lem:root}
Equations~\eqref{eq:source} and~\eqref{eq:root} give the optimum.
\end{lemma}
\begin{proof}
In \eqref{eq:source} the prefix through job $i$ has used only releases at most its final start. The local table uses releases strictly beyond that start. Both parts have indices at most $i$. Thus the additional jobs in \eqref{eq:root} are disjoint from them. The conditions in \eqref{eq:window} and the exclusion of $E$ guarantee that these jobs fit. The right batch now has exactly $t-y$ jobs.

For coverage, start with the optimum in \cref{lem:edf}. Let $j$ be its largest selected index. Jobs strictly after its batch are in $E_j(u)$. The terminal record for its schedule through that batch therefore suffices to finish by \eqref{eq:source}. It remains to show that a record is available for each such required prefix.

Consider a prefix ending with $j$ in the batch $[x_y,x_t)$. Let $i$ be the largest selected index in all strictly preceding batches, or zero if there is none. If $i>0$, apply induction to the prefix through the batch of $i$. Every job of index at most $i$ scheduled after that batch is released after its start. Thus the local table in \eqref{eq:source} covers these jobs, including the $q$ of them in the batch of $j$. In particular $q<K$. Replacing the record of $i$ by a better one at the same key preserves the availability and the set of eligible later jobs. If $i=0$ use the empty predecessor and $q=0$.

If $q>0$ then $d_i\ge x_t$, since some job of smaller index fits the final batch. Otherwise one may advance $i$ past any jobs expiring before $x_t$, by the propagation at $q=0$. No such job belonged to the final batch. Therefore $x_t\le d_{i+1}$ in either case. The remaining members apart from $j$ lie in $(i,j)\setminus E$. Their total weight is bounded by the heaviest-weight term of \eqref{eq:root}. This proves coverage by induction. When computing $Z_n$, propagation also accounts for all skipped indices above $j$ and the empty schedule.
\end{proof}

\subsection{Computing the predecessor tables}\label{sec:prep}

For each $i$ take the $K-1$ largest releases among indices below $i$, using index to break ties, or all of them if fewer exist. List their indices in increasing order, padded on the left by zeros up to length $K-1$. Write $a_f(i)$ for position $f$ and let $d_0=-\infty$. Each $a_f(i)$ is nondecreasing in $i$, because an update may replace one index by a larger one. Every set $E$ used in \eqref{eq:source} is contained in this list. For $q>0$ we can therefore store $Z_i$ by $b,q$ and the number
\[
 e=\card{\set{f:d_{a_f(i)}<D}}
\]
instead of by the exact $D$. If $e=K-1$ there is no possible positive count. Use one additional array over $b$ for $q=0$.

For fixed $i,\eta$, all records $\mathcal T_i(\eta,A)$ have the same exclusion set $E$. We can therefore use a common release rank $\rho$, defined by $a_\rho=\max\{r_j:j\le i,\ j\notin E\}$. This release date is at most the recorded start and gives exactly $E=\set{j<i:r_j>a_\rho}$. Use the prefix of $Q$ ending just before $i$. For $B\ge K$ use the row $(a_\rho,A)$. For $B<K$ use the row $(u,A)$ of the actual preceding batch in that record. Both release cutoffs keep exactly the members of $E$ from the chosen prefix.

For each availability group, compute a vector indexed by the right boundary columns $(b,D,q)$. Each entry is the maximum in \eqref{eq:source} over the availability times $A$ in that group. If the prefix ends at a block boundary, or the requested column belongs to the set $\Gamma$ updated at every step, scan the retained entries. All other non-early columns have value $-\infty$.

For early columns inside a block, add $\mathcal T_i(\eta,A)$ to a copy of the corresponding row of $P^0$ for each $A$ in the group. Initialize the vector with the column maxima of these rows. Give the jobs of the block prefix the first deadline of the block and insert them in release order, skipping those outside $E$. Each insertion acts on the vector by the ordinary recurrence. As in \cref{sec:block-update}, a split at batch $\beta$ uses the current vector at the top count of $\beta$ and the unchanged right factor $P^0$. That factor is independent of $A$, so maximization over $A$ commutes with the update. The skip and right placement also commute with it. Carry an attaining $A$ at each entry. Each of $O(\sqrt C)$ insertions scans $O(N)$ candidate batches for each of $O(NC)$ columns, so the vector costs $O(N^2 C^{3/2})$ time, including initialization.

For $q>0$ and a given $e$, the padded list determines which deadlines in $E$ have expired. At each $\bar b$ use any column deadline $\bar D$ giving exactly this test on $E$. Only jobs in $E$ can be assigned to the right batch, so any such column gives the same value. If none exists, the rounding construction rules out a finite candidate. For $q=0$ use $+\infty$. The lookup can be prepared by scanning the columns at each $\bar b$ and tabulating the number of expired deadlines of $E$. This costs $O(NK)$ time per vector.

For each $e,q$, the local grid partitions the possible batch starts into $O(\nu K^2)$ intervals on which the vector entry is constant. Build a segment tree on the global grid indices. Locate each interval's endpoints by binary search and update the maximum at each maximal node contained in the interval, in $O(L)$ time per interval. After all updates, propagate maxima from the root to the leaves. Over $i,\eta$ and availability groups there are $O(nM/(\nu K))$ vectors. Vector calculations and range updates together take $O(nM(\nu K^3 C^{7/2}+K^2 C L))$ time, including scans of the resulting $O(nMKC)$ entries.

\subsection{Grouping transitions with excluded jobs}

To evaluate \eqref{eq:root}, we need two minor extensions of \cref{lem:transfer}. For a fixed exclusion set $E$, use $H_E$ in place of $H$, with the upper count bound in each interval equal to the number of jobs outside $E$. Also allow the two index intervals to touch. The proof is unchanged. Removing $E$ preserves inclusion of nested intervals and cannot increase the lengths of the outer parts. When the intervals touch, the common middle part is empty and admits only count zero. The penalty argument needs only that the source and the three parts use disjoint jobs of total weight at most $\overline{W}-1$.

We use \cref{lem:rect} to partition the window tests as in \cref{sec:group}. Follow the prefix recursion of \cref{sec:prefix-recursion}, using \eqref{eq:root} in step~2. At leaf $i$, all updates to $\mathcal T_i$ are complete, so we can prepare $Z_i$, including propagation from $i-1$ when $i>0$.

Fix a node and a progression. For $q=0$ partition the pairs $(i,t)\in I_0\times[n]$ by $x_t\le d_{i+1}$. For $q>0$ fix the count $e$ of \cref{sec:prep}. Its lower test is $d_{a_e(i)}<x_t$ when $e>0$ and its upper test is $x_t\le d_{a_{e+1}(i)}$. They are monotone and imply $x_t\le d_{i+1}$. This gives rectangles $I\times T$ for each of $O(KC)$ choices of $(q,e)$, counting $q=0$ once.

For $j\in J_0$ and $0\le y<n$, fix $0\le\eta<K$. Write $R_f(j)$ for the $f$th largest release in the first $j$ jobs, using $-\infty$ for missing entries and $R_0(j)=+\infty$. The two conditions $r_j\le x_y$ and $|E_j(x_y)|=\eta$ together are equivalent to
\begin{equation}\label{eq:levels}
 R_{\eta+1}(j)\le x_y<R_\eta(j-1).
\end{equation}
In fact at most $\eta$ releases through $j$ and at least $\eta$ through $j-1$ must exceed $x_y$. Both bounds are nondecreasing, giving rectangles $J\times Y$. Within each rectangle, increasing $j$ can only add excluded indices and increasing $y$ can only remove them. Since their number remains $\eta$, the set $E$ cannot change.

For each possible release rank of $x_y$, including rank zero, and each $\eta$, there is at most one such set $E$ over all $j$. Hence $O(RK)$ sets suffice. Give each pair of rank and count its own identifier, identifying the actual set as needed by a prefix scan. A rectangle can use the identifier at any one of its points. For each set precompute all $H_E$ in $O(n^3)$ time and space by scanning the jobs in weight order for each interval, ignoring excluded jobs. This fits the claimed bounds.

Pair the two rectangle families. Apply \cref{lem:transfer} with $P(i,y)=Z_i(x_y,x_t,q)$, which is independent of $t$ in the current rectangle, with output job indices shifted to $j-1$, and offset $q+1$. The condition $i\le j-1$ suffices. Add $w_j$ to each finite result. For $B=n$ the shifted count already ensures a positive size. For $B<n$ first partition $T\times Y$ by $t-B\le y<t$, then apply the lemma on each product of the new intervals.

\begin{proof}[Proof of \cref{thm:trade}]
For fixed $(e,q,\eta)$, the analysis of \cref{sec:work} gives $O(Rn^3L^{\lambda_B})$ time for all transfers. Since there are $O(K^2C)$ choices of $(e,q,\eta)$, evaluating \eqref{eq:root} takes $O(nMK^2CL^{\lambda_B})$ time. The work of \cref{sec:prep} fits the time bound since $2\alpha-2\ge3$ and $(3\alpha-1)/2\ge7/2$. Together with \cref{sec:tile} this proves the time bound. The local tables, the tables $\mathcal T$ and $Z$, the weight sums and the temporary arrays fit the stated space bound.

Store the winning indices at each update. In \eqref{eq:source}, reconstructing the local schedule identifies the $q$ jobs assigned to the right boundary batch. For an early column at a prefix ending inside a block, recompute the vector for the winning $A$ alone and record its choices. All further requests are to retained entries, with recovery as in \cref{thm:block}. Equation~\eqref{eq:root} adds the indicated heaviest jobs and $j$. We reconstruct at most $n$ local schedules, each costing $O(C^{3/2}N^2+K^2 NC)$ for the vector and at most $O(K^2)$ rescans of $O(NC)$ candidates. This fits the time bound. \Cref{lem:root} gives optimality.
\end{proof}

\subsection{Fixed containment}

\begin{proposition}\label[proposition]{prop:fixed}
For fixed $K$ an optimal schedule can be constructed in $O(Rn^3\min\{B,L^{\lambda_B}\})$ time and $O(Rn^3)$ space.
\end{proposition}
\begin{proof}
For fixed $K$, \cref{thm:trade} gives the logarithmic factor even with direct products. It remains to attain $O(BRn^3)$ time by considering each batch size separately.

For each record $\mathcal T_i(\eta,A)$, the set $E$ in \eqref{eq:source} has fewer than $K$ jobs. For fixed $e,q$, enumerate their assignments to interior batches, the $q$ reserved positions and the omitted set. Start each interior batch as early as possible. Discard assignments that exceed the maximum batch size $B$ or violate a deadline. The earliest right start is then the maximum of the final availability ($A$ if there are no interior batches) and the releases of the $q$ reserved jobs. Since $e$ fixes the deadline test, the assignment remains feasible at all later starts with the same $e$. Mark its value in \eqref{eq:source} at the first grid point at or above this threshold, if any, and propagate maxima forward.

Each threshold is $z+xp+ys$ with $z=A$ or a release in $E$ and $0\le x,y\le K$. For constant-time lookup, sort all points $r+xp+ys$ with release $r$ and coefficients up to $n+K$, recording the least grid point at or above each, if any. This takes $O(ML)$ time.

Sweep the grid in increasing order. At time $b$, process completions first, then records becoming available, then marks at $b$. Finalize the $Z_i$ in increasing order of $i$, including propagation for $q=0$. This order works even for $s=0$, since a batch completing at $b$ reads only values at its strictly earlier start.

For each progression, completion $x_t$, size $1\le v\le\min\{t,B\}$ and count $0\le q\le\min\{K-1,v-1\}$, put $y=t-v$. Apply the search of \cref{prop:size} to \eqref{eq:root}, omitting the row constant $w_j$. Use rows $j$ with $r_j\le x_y$ and columns $i$ with $d_{i+1}\ge x_t$ and finite $Z_i(x_y,x_t,q)$. The reward selects $v-q-1$ jobs from $(i,j)$, excluding the same set $\set{k:r_k>x_y}$ in every row. Tabulate these rewards for all release ranks in $O(Rn^3)$ time and space.

Finite entries form growing prefixes since $i<j$ and sufficiently many eligible jobs must lie in $(i,j)$. The gain argument of \cref{prop:size} applies, with zero gain for an excluded job or a zero count. Thus each of $O(BRn^2)$ searches takes $O(n)$ time. Marking and propagation take $O(nM)$ time since the number of marks per record depends only on $K$. Storing the tables and an attaining choice per entry takes $O(Rn^3)$ space and permits the same reconstruction as in \cref{thm:trade}.
\end{proof}

\section{Combining deletions and containment}

We combine the treatment of exceptional jobs in \cref{sec:extra} with the algorithm for bounded containment in \cref{sec:local}. This allows us to exploit a small containment bound $K$ after setting aside a few exceptional jobs. For example, take the disjoint pairs from \cref{sec:intro} and add one window enclosing every pair. Both $K$ and $h$ are linear in $n$. Setting aside the enclosing window leaves $K=2$. Thus \cref{thm:hybrid} gives polynomial time on this family, whereas the bound of \cref{thm:extra} is exponential.

\begin{theorem}\label{thm:hybrid}
Let $\ex$ be a specified set of $f$ exceptional jobs. Define $K$ on the remaining ordinary jobs, with $K=1$ if none remain, and put $\kappa=K+f$. Keeping all jobs eligible, an optimum is constructible in $O(3^f nM(\kappa^{10}+\kappa^3L^{\lambda_B}))$ time and $O(2^f nM \kappa^6)$ space.
\end{theorem}
\begin{proof}
We apply the algorithm of \cref{thm:trade} to the ordinary jobs, keeping track of which exceptions may still be selected. Since each local subproblem contains fewer than $K$ ordinary jobs, adding the exceptions leaves fewer than $\kappa$ jobs.

Number the ordinary jobs in deadline order, but use the release ranks and grid of all jobs. Index each $\mathcal T_j$ and $Z_i$ also by the set $S\subseteq\ex$ of permitted exceptions, counting only the weights of those selected. At $i>0$ we divide $S$ between the prefix through the batch of $i$ and the local subproblem. Thus in place of \eqref{eq:source} we maximize
\[
 \mathcal T_i(Y,\eta,A)+P\bigl(A,E\cup(S\setminus Y);b,D,q\bigr)
\]
over $Y\subseteq S$ and the records $(\eta,A)$. Here $q\le\min\{\kappa-1,B-1\}$ counts all jobs already assigned to the right batch. Batches preceding the first ordinary job contain only exceptions, so $Z_0(S;b,D,q)=P(\min\grid,S;b,D,q)$. Apply \eqref{eq:root} for each $S$, adding only ordinary jobs. For the final answer take $S=\ex$.

The proof of \cref{lem:root} needs one change. If $q>0$, the assigned jobs may all be exceptions, so we can no longer infer $D\le d_i$. Propagate from $Z_{i-1}$ to $Z_i$ whenever $q=0$ or $D>d_i$. In the latter case, no ordinary job of index at most $i$ can belong to the right batch.

Indeed, take an optimum as in \cref{lem:edf} and choose the largest ordinary index $i$ in the preceding batches, or zero if there is none. For $i>0$ take $Y$ to consist of the exceptions used through the batch of $i$. Every ordinary job of index at most $i$ scheduled later belongs to $E$, and every later exception belongs to $S\setminus Y$. Thus the local table covers these jobs, including those in the right batch. The same decomposition covers the suffix after the last batch containing an ordinary job. Conversely, the two parts use disjoint sets of exceptions, so the feasibility and penalty arguments are unchanged.

To compute the local tables, use the shared grids with $\kappa$ in place of $K$ and the full set of extra rows and columns of \cref{sec:tile}. Count all jobs when grouping release ranks. If no ordinary job is released by $a_\rho$, set $i_\rho=0$ and $J_\rho=\varnothing$. Adding all exceptions to each union $Q$ leaves $|Q|=O(\kappa)$, so extending each grid by $|Q|$ steps per coefficient suffices.

For each ordinary prefix in $Q$ and each subset of exceptions, apply \eqref{eq:split} directly to the last job in their combined deadline order. Removing it shortens the prefix or deletes one exception. An exception released by the start of the preceding batch may still be unused, so the extra left boundary row $(a_\rho,A)$ applies its release cutoff only to ordinary jobs. For rows corresponding to interior batches, the release cutoff applies to all jobs. Since each interior start is at least $A\ge a_\rho$, any ordinary job passing the new cutoff also passes the original one. For $Z_0$ use $\rho=1$ and the empty ordinary prefix.

It remains to implement propagation. Merge the $f$ exceptional deadlines into every padded list of \cref{sec:prep}, including the list at zero. Each order statistic remains nondecreasing. Impose the monotone upper bound $D\le d_{i+1}$ also for $q>0$. If an interval of completion times with fixed $e$ includes a point above $d_i$, all ordinary entries of list $i$ have expired throughout that interval. The same holds for list $i-1$ by monotonicity. The two lists therefore give the same $e$, so we may propagate over the entire interval. Where $D\le d_i$ this simply skips job $i$.

Write $\nu'=\min\{R,\kappa\}$. Each of $O(nM/(\nu'\kappa^3))$ pairs of groups has $O(2^f\kappa)$ layers with $N'=O(\nu'\kappa^3)$ rows and $O(N'\kappa)$ columns. Scanning $O(N')$ candidate batches per entry takes $O(2^f nM(\nu')^2\kappa^8)$ time in total, with $O(2^f nM\nu'\kappa^5)$ space.

For each of the $3^f$ pairs $Y\subseteq S\subseteq\ex$, compute the vector maxima and range updates of \cref{sec:prep}, now reading every prefix directly. This costs $O(3^f nM(\nu'\kappa^5+\kappa^3L))$ time. The transfers take $O(2^f nM\kappa^3L^{\lambda_B})$ time. Processing one pair at a time and retaining the best score and its witness gives the stated bounds since $\nu'\le\kappa$.
\end{proof}

\section*{AI assistance}
I directed the research and used AI agents, including Astra and Opus, to develop the ideas, algorithms and proofs presented in this paper and to draft and revise the manuscript.

\end{document}